\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the sixty-second paper in the series \emph{Complex Geometry of Integers}.}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Hil}{\mathcal H}
\newcommand{\cR}{\mathcal R}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\splus}{n_+}

\newcommand{\ol}{\overline}
\newcommand{\inn}[2]{\langle #1,#2\rangle}

\hypersetup{pdftitle={CGI 62 — Sharp Bounds and a Doubling Threshold for Singular Values of Resolvent Commutators}}
\title[CGI 62 --- Resolvent commutators]{CGI 62 --- Sharp Bounds and a Doubling Threshold\\
for Singular Values of Resolvent Commutators}

\begin{document}
\begin{abstract}
Let \(A,B\ge0\), \(\|X\|\le1\), \(D=AX-XB\) and
\(Y_z=(I+zA)^{-1}D(I+zB)^{-1}\). For \(\operatorname{Re}z\ge0\) and \(d>0\) we
determine the least factor comparing the number of singular
values of \(Y_z\) above \(d/|1+zd|\) with that of \(D\) above
\(d\). For \(z>0\) this factor is two when \(0<zd<1\) and one
when \(zd\ge1\). Three-by-two matrices realize every strict
transition. We also find the optimal constant in the individual
singular-value inequality on each ray for every fixed index
\(j\ge3\). It increases from one on the imaginary axis to
\(1.020601493956998602\ldots\) on the positive real axis.
Three-by-three matrices give the limiting extremal family.
The count theorem has a direct algebraic proof. The ray theorem uses a finite
rational interval certificate.
\end{abstract}
\maketitle

\section{Counting singular values at three scales}
Both singular values decrease in the following example, yet the
number above the corresponding threshold follows
\(1\to2\to1\). Fix
\[
 A=\diag(50,18/19,0),\qquad B=\diag(0,22/19),\qquad
 X=\frac1{19}\begin{pmatrix}6&6\\18&-1\\-1&18\end{pmatrix}.
\]
Then \(X^*X=I\). Put \(D=AX-XB\) and
\(Y_z=(I+zA)^{-1}D(I+zB)^{-1}\). For real \(z\ge0\), the
scalar map \(x\mapsto x/(1+zx)\) takes the initial threshold
\(d=1\) to \(h_z=1/(1+z)\). We count values strictly above \(h_z\).
\[
\begin{array}{ccrrc}
\toprule
 z & h_z & s_1(Y_z) & s_2(Y_z) & \#\{j:s_j(Y_z)>h_z\}\\
\midrule
 0 & 1 & 22.09551 & 0.99956 & 1\\
 1/4 & 4/5 & 1.66153 & 0.80162 & 2\\
 1 & 1/2 & 0.58331 & 0.49606 & 1\\
\bottomrule
\end{array}
\]
From \(z=0\) to \(z=1/4\) the second singular value falls by less
than the threshold. At \(z=1\) it lies below the threshold again.

The counts follow from exact arithmetic. Put
\(M_z=(1+z)^2Y_z^*Y_z-I\). In row order the determinants are
\[
 -\frac{7356575391}{16983563041},\qquad
 \frac{754077866309}{55987013107809},\qquad
 -\frac{491780535271}{86672916009241}.
\]
A negative determinant gives one positive eigenvalue.
The middle matrix is positive definite since its first diagonal
entry is \(126613231/64593369>0\) and its determinant is positive.
The program \texttt{anc/opening.py} also certifies the five
decimal places in the table using rational bounds.

\subsection{Setting}
Let \(A,B\) be bounded positive semidefinite operators on complex
Hilbert spaces \(\Hil_1,\Hil_2\), respectively, and let
\(X:\Hil_2\to\Hil_1\) be a contraction. For \(\Rea z\ge0\) we write
\[
 g_z(x)=\frac{x}{1+zx},\qquad
 Y_z=g_z(A)X-Xg_z(B)=(I+zA)^{-1}D(I+zB)^{-1}.
\]
Define \(s_j(F)=\inf_{\rank L<j}\|F-L\|\), \(d_j=s_j(D)\) and
\(n_F(d)=\dim\mathbf1_{(d,\infty)}(|F|)\Hil_2\), with every
infinite dimension recorded as infinity. Then \(s_j(F)>d\)
exactly when \(n_F(d)\ge j\). In fact the spectral subspace
above \(d\) contains a \(j\)-dimensional subspace on which the
norm ratio has minimum greater than \(d\) if its dimension is at
least \(j\). Otherwise removing the part above \(d\) is a
rank less than \(j\) approximation. The strict endpoint in this
convention matters below.

\begin{thm}[Counting transition]\label{t:count}
For \(d>0\) let \(t=|z|d\), \(\lambda=|1+zd|\), and put
\begin{equation}\label{eq:Delta}
 \Delta=\lambda^2(\lambda-1)^2-t^2(\lambda^2-1)-t^4 .
\end{equation}
The least factor valid for all \(A,B,X\) in
\begin{equation}\label{eq:count}
 n_{Y_z}(d/\lambda)\le K\,n_D(d)
\end{equation}
is one for \(\Delta\le0\) and two for \(\Delta>0\).
For every \(\Delta>0\), examples with \(X\) an isometry given by a three-by-two
matrix have counts two and one, respectively.
\end{thm}

For real \(z>0\) we have \(\Delta=t^2(1-t^2)\).
On the imaginary axis the factor is always one. To describe the
other rays write \(c=\Rea z/|z|\), \(v=c^2\), and \(q=t/c\)
when \(c>0\). There is a single transition \(q=\tau(v)\).
It is the positive root of
\begin{equation}\label{eq:J}
 J(v,q)=\left(\frac{\lambda(2+q)}{1+\lambda}\right)^2-2q(1+q)=0,
 \qquad \lambda=\sqrt{1+v q(2+q)}.
\end{equation}
Indeed \(\Delta=v^2 q^2 J(v,q)\). If \(T=\lambda(2+q)/(1+\lambda)\),
then \(T\le1+q\) and
\(1-T_q=(1+\lambda-v(2+q))/(\lambda(1+\lambda)^2)\ge0\)
by \(1+vq\le\lambda\le1+q\).
Thus \(J_q\le-2q\), \(J(v,0)=1\), and \(J\) strictly increases
with \(v\) for \(q>0\). The root increases analytically from
\(\tau(0)=(4\sqrt2-2)/7\) to \(\tau(1)=1\). Counts can double
exactly for \(0<q<\tau(v)\).

\begin{cor}\label{c:indices}
Fix \(s_{k+1}(D)=d>0\), \(k\ge0,\ m\ge1\). The supremum of
\(s_{k+m}(Y_z)\) equals \(d/\lambda\) if \(m>k\) or
\(\Delta\le0\). It strictly exceeds \(d/\lambda\) otherwise.
\end{cor}
\begin{proof}
The upper bounds follow from \(n_D(d)\le k\).
Copies of the scalar triple \((d,0,1)\) give equality. In the
remaining case the construction in Section~\ref{s:example}
has \(s_2(D)=d\). Take \(m\) copies and add \(k-m\) scalar
blocks \((a,0,1)\) with \(a>d\). The function \(a/|1+za|\)
is strictly increasing on \([0,\infty)\).
\end{proof}

\subsection{The sharp factor for a single singular value}
A count records the presence of an excess. Its size is measured
by the following constant.
\begin{thm}[Sharp constant on a ray]\label{t:ray}
For \(z\ne0\), every \(j\ge1\) satisfies
\begin{equation}\label{eq:ray}
 s_j(Y_z)\le C(c)\frac{d_j}{|1+z d_j|},\qquad
 C(c)=\sqrt{1+c^2 W(c^2)} .
\end{equation}
The real analytic function \(W\) is specified by
\eqref{eq:G}--\eqref{eq:W} and Appendix~\ref{app:boxes}.
It satisfies \(0.041<W<0.046\) and
\(-0.0043<W'<-0.0033\). Thus \(C\) is strictly increasing,
with
\[
 C(0)=1,\qquad
 1.020601493956998601<C(1)<1.020601493956998603.
\]
For each fixed \(j\ge3\) and each fixed ray the constant is
optimal, already over finite matrices. More generally the same
constant is optimal for \(s_{k+m}(Y_z)\) compared with
\(d_{k+1}/|1+zd_{k+1}|\) when \(k\ge2m\), \(m\ge1\).
For \(c>0,\ d_j>0\) the inequality in \eqref{eq:ray} is strict.
\end{thm}

For \(j=1\) the optimal factor is one by
Corollary~\ref{c:indices}. For \(j=2\) it exceeds one on each
ray with \(c>0\). Its exact value on these rays remains open here.
If \(d_j=0\), the rank is less than \(j\) and \eqref{eq:ray}
follows at once. For a prescribed nonzero \(z\) the full range
of scales \(t=|z|d_j\) is obtained by rescaling \(A,B\).

\subsection{Relation to weak majorization}
Herrera \cite[Conjecture 1.8]{H} and Lazarevi\'c
\cite[Conjecture 6.1 and Proposition 6.2]{L} considered norm and
weak majorization comparisons. For positive real \(z\) the
rational kernel obeys
\[
 \sum_{j=1}^k s_j(Y_z)\le\sum_{j=1}^k g_z(d_j)\qquad(k\ge1)
\]
as a special case of \cite{RH}. The product estimate in \cite{RH}
also applies on the right half-plane. That work proves the individual comparison on
the imaginary axis and gives a real counterexample at the second
index \cite[Example~5.1]{RH}. The work coordinated by
Floris Alderliefste \cite[Example~7.1]{Ald} gives a three-by-three
example at the third index for \(f(x)=x/(x+14)\).
Since \(14f(x)=g_{1/14}(x)\), the same example applies to our
normalization. We classify the excess at every scalar threshold
and determine its largest relative size from the third index onward.
The proofs use only the rational kernel and are independent of
the prefix inequalities.

\section{One and two tests for positive spectrum}\label{s:tests}
Replace \(A,B,z\) by \(A/d,B/d,zd\). Both differences are divided
by \(d\), so in the counting problem we work at \(d=1\).
The case \(z=0\) is immediate. Henceforth \(t=|z|>0\).
On \(\Hil_1\oplus\Hil_2\) let
\[
 N=A\oplus B,\quad K=\begin{pmatrix}0&X\\-X^*&0\end{pmatrix},
 \quad H=NK-KN,\qquad R_z=|I+zN|^{-1}.
\]
Here \(K\) denotes an operator. We have \(K^*=-K\), \(\|K\|\le1\).
The upper right block of \(H\) is \(D\), and that of \(R_z H R_z\)
differs from \(Y_z\) only by left and right unitary factors.

For a proposed output threshold \(h>0\) write
\begin{equation}\label{eq:tn}
 m=hct,\qquad n=ht^2,\qquad T=H-hI-2mN-nN^2 .
\end{equation}
The local symbols \(m,n\) in the square identities are real
coefficients. Since \(R_z T R_z=R_z H R_z-hI\), polar decomposition
of the off-diagonal block and invariance of positive inertia under
invertible congruence give
\begin{equation}\label{eq:inertia}
 n_{Y_z}(h)=\splus(T),\qquad
 n_D(1)=\splus(H-I)=\splus(-H-I),
\end{equation}
where \(\splus\) counts the strictly positive spectral subspace.
For clarity, the nonzero part of a self-adjoint dilation of \(D\)
is unitarily equivalent to \(|D|\oplus(-|D|)\) on the two
copies of the support of \(|D|\). The positive spectral dimension
is the supremum of the dimensions of finite subspaces on which
the form is strictly positive. This description also proves the
congruence assertion without compactness.

The next identity supplies both tests needed in the paper.
Use real scalars \(e,A_0,B_0,a,b,\ell\), with \(a,b\ge0\), and put
\[
 P=I-eK,\quad U=A_0I+B_0K,\quad V=-B_0I+A_0K,\qquad
 C_0=B_0+eA_0,\quad D_0=A_0-eB_0 .
\]
Assume \(aC_0B_0=bD_0A_0\) and set
\begin{align}
 q_0&=aA_0^2-bB_0^2,\qquad r_0=aA_0C_0+bB_0D_0,\qquad
 w=e+(a+b)A_0B_0,\notag\\
 L&=r_0\ell^2-m,\qquad
 \zeta=1-q_0-2r_0\ell-eL,\qquad U_0=LI+\zeta K-wK^2,\notag\\
 Q(s)&=n\big[h(1+e^2s)-a(A_0^2+B_0^2s)-b(B_0^2+A_0^2s)\big]
       -(L+ws)^2-\zeta^2s .
 \label{eq:Q}
\end{align}

\begin{lem}\label{l:squares}
With the preceding notation,
\begin{align}
 &aU^*(H-I)U+bV^*(-H-I)V-P^*TP \notag\\
 &\quad=2r_0(K-\ell P)^*N(K-\ell P)
       +n(NP-U_0/n)^*(NP-U_0/n)+Q(-K^2)/n .
 \label{eq:squares}
\end{align}
If \(r_0,Q(0),Q(1)\ge0\), then \(n_{Y_z}(h)\le2n_D(1)\).
If also \(b=0\), then \(n_{Y_z}(h)\le n_D(1)\).
\end{lem}
\begin{proof}
Use the real part of the inner product and put
\(v=Kx,\ u=Px,\ y=Nu\). Then
\(NUx=A_0y+C_0 Nv\) and \(NVx=-B_0y+D_0 Nv\).
In the left side of \eqref{eq:squares} the coefficient of
\(\inn{Nv}{K^2x}\) vanishes by the assumed relation.
The terms involving \(N\) reduce to
\[
 2r_0\inn{Nv}{v}
 +2\inn{y}{(q_0-1)v+wK^2x+mu}+n\|y\|^2 .
\]
Complete the squares first in \(N^{1/2}(v-\ell u)\) and then
in \(y-U_0x/n\). Since \(U_0^*U_0=(LI-wK^2)^2-\zeta^2 K^2\),
the remaining terms give \eqref{eq:Q}.
The operator \(-K^2\) is a positive contraction and
\[
 Q(s)=(1-s)Q(0)+sQ(1)+w^2s(1-s).
\]
Thus the right side is positive semidefinite. The operator \(P\)
is invertible since it is normal and \(P^*P\ge I\).
Pull the positive spectral subspace of \(T\) back by \(P^{-1}\).
The map taking \(x\) there to the projections of \(Ux,Vx\)
onto the respective positive subspaces of \(H-I,-H-I\) is
injective. A nonzero vector in its kernel would give a negative
value on the left of \eqref{eq:squares}. If \(b=0\) the first
projection alone suffices. Use \eqref{eq:inertia}.
\end{proof}

\section{The optimal counting factor}\label{s:count}
\subsection{Upper bounds}
Take \(h=1/\lambda\), \(g=(1-h)/(1+h)\), \(\delta=1-h\),
and \(p=1-m/\delta\). Then \(0<g<1\), \(0\le p\le1\) since
\(\lambda\ge1+ct\), and \(hn=\delta^2+2h\delta p\). Choose
\begin{align*}
 A_0&=1+eg,\qquad B_0=g-e,\qquad
 \ell=\frac{1/h-e}{1+e^2},\\
 a&=\frac{(1-g)^2 A_0(1-\delta p)}{(1+g^2)^3},
 & b&=ag B_0/A_0 .
\end{align*}
Both choices \(e=g\) and \(e=1-\sqrt2\) give \(a>0,\ b\ge0\).
We have \(C_0=g(1+e^2),\ D_0=1+e^2\), whence the cancellation
in Lemma~\ref{l:squares}, and
\[
 r_0=\frac{g(1+e^2)^2(1-g)^2(1-\delta p)}{(1+g^2)^2}>0.
\]
Substitution gives \(Q(1)=0\). For instance
\(L+w=n(1+e/h)/(1+1/h^2)\) and
\(\zeta=n(1/h-e)/(1+1/h^2)\).
For \(e=g\), \(b=0\) and direct simplification yields
\[
 Q(0)=\frac{g^2}{(1+g)^2}
 \big[4(1-g)^2p^2+4(1-g)(1+2g)p+(3g-1)(1+g)\big]
 =-\frac{(1-g)^4}{4(1+g)^2}\Delta .
\]
This proves the factor one when \(\Delta\le0\).

For \(e=1-\sqrt2\) put \(u=\sqrt2\). The other endpoint is
\begin{align*}
 Q(0)=\frac{4g^2}{(1+g)^2(1+g^2)^4}
 \left[g(1+g)P_0(g)+2(1-g)pP_1(g)+(1-g)^2p^2P_2(g)\right].
\end{align*}
For direct verification, the coefficient lists in increasing
powers of \(g\) are
\begin{align*}
 P_0&=(4-2u,-27+18u,21-12u,6-4u,-6+6u,9-6u,1),\\
 P_1&=(2-u,-5+4u,-6+5u,39-24u,6-3u,-3+4u,14-9u,1),\\
 P_2&=(1,-6+4u,27-16u,12-8u,-21+16u,18-12u,1).
\end{align*}
All coefficients of \(P_1\) are positive. In \(P_0,P_2\) the
first three terms form a positive quadratic with negative
discriminant and all higher coefficients are positive. Therefore
\(Q(0)>0\). This proves the upper factor two everywhere.
A scalar triple \((a,0,1)\) with \(a>1\) always gives two equal
counts of one.

\subsection{The transition is attained in three rows}\label{s:example}
Let \(\Delta>0\), \(L=\lambda^2\), \(w=1+ct\). In \(\R^2\) take
\[
 P=\diag(1,0),\quad Q=I-P,\quad e=(1,1)\tr/\sqrt2,\quad
 f=(1,-1)\tr/\sqrt2,\quad E=ee\tr .
\]
Set
\[
 u=1-\frac{L(2ct+t^2)}{2wt^2},\quad
 a=1+\eps u/2,\quad b=1+\eps(1-u/2),\quad
 S=I-\eps E,\quad r=\sqrt{2\eps-\eps^2}.
\]
Fix a sufficiently small \(\eps>0\), so \(a,b>0\), and let
\[
 A=T\oplus aP,\qquad B=bQ,\qquad
 X=\begin{pmatrix}r e\tr\\ S\end{pmatrix}.
\]
Then \(X^*X=I\). Write \(D_0=aPS-SbQ\). The top row of \(D\)
is \(r e\tr(TI-bQ)\), and the other rows form \(D_0\).
As \(T\to\infty\), \(s_1(D)/(rT)\to1\), while
\[
 s_2(D)^2\longrightarrow d_\eps^2=\|D_0 f\|^2
 =1+\frac{u^2-3}{4}\eps^2+\frac{(u-2)^2}{16}\eps^4.
\]
Indeed the determinant of \(D^*D\), divided by \(r^2 T^2\),
tends to \(\|D_0 f\|^2\) in the basis \(e,f\).

Write \(\cR(x)=|1+zx|^2\). In the limit, congruence of
\(L Y_z^*Y_z-I\) by the right denominator gives the matrix
\[
 H_\eps=L\left[\frac{r^2}{t^2}E+
       D_0\tr\left(Q+\frac{P}{\cR(a)}\right)D_0\right]
           -(P+\cR(b)Q).
\]
Here \(H_0=0\), and differentiation gives
\[
 H'_0=\begin{pmatrix}
 wu/L+L/t^2-1&L/t^2\\L/t^2&w(2-u)+L/t^2-L
 \end{pmatrix}
 =\frac1{t^2}\begin{pmatrix}C_0/L&L\\L&C_0\end{pmatrix},
\]
where \(C_0=wt^2+L(w-t^2/2)\).
The identity \(2(C_0-L^{3/2})=\Delta\) proves \(H'_0>0\).
Dividing \(A,B\) by \(d_\eps=1+O(\eps^2)\) leaves the first
variation unchanged, since the limiting top-row term
\(r^2 E/t^2\) is invariant under this scaling. First choose
\(\eps>0\) small enough for strict positivity of the normalized
limit. Then take \(T\) sufficiently large and divide \(A,B\) by
the actual \(s_2(D)\) before forming the output. By continuity
both output singular values exceed \(1/\lambda\) and the input
has exactly one singular value above one. Rescaling proves
Theorem~\ref{t:count}.

\section{Algebraic data for the sharp ray constant}\label{s:branch}
In the rest of the proof \(d_j=1\) after scaling. We can restrict
to \(c>0\) by Theorem~\ref{t:count}. We retain \(v=c^2\), with
\(v=0\) included in the algebraic continuation.
For variables \(u,H_0,x,y\) define
\begin{align}
 h&=1-v H_0,\qquad B_*=1-vu^2+y^2,\notag\\
 G(u,H_0,x,y;v)
 &=8u^2 h(1-vx^2)x(1-x)B_* \notag\\
 &\quad-\big[(H_0+hx^2)B_*+2ux(vux-y)\big]^2 .\label{eq:G}
\end{align}
Use \(G_H\) for the partial derivative in \(H_0\). We take the
solution \((d_*,H_*,x_*,y_*)\) specified in
Appendix~\ref{app:boxes} of the four equations
\begin{equation}\label{eq:system}
 G=G_x=G_y=0,\qquad (h+vu)G_u+(h+u)G_H=0.
\end{equation}
Put \(h_*=1-vH_*\), and define
\begin{equation}\label{eq:W}
 W=2(d_*-H_*)+d_*^2+v(H_*^2-2d_*H_*),\qquad
 q_*=d_*/h_*,\qquad C=\sqrt{1+vW}.
\end{equation}
Here \(d_*\) denotes a scale in \eqref{eq:G}, distinct from an
input singular value. We have \(C^2=h_*^2+2vd_*h_*+vd_*^2\).

\begin{lem}[Algebraic bounds]\label{l:data}
The specified solution is real analytic on a neighborhood of
\([0,1]\). The bounds on \(W,W'\) in Theorem~\ref{t:ray} hold, and
\[
\begin{gathered}
 .106<d_*<.121,\quad .085<H_*<.105,\quad
 .158<x_*<.174,\quad .285<y_*<.288,\\
 .914<h_*\le1,\qquad .116<q_*<.121,\qquad -.30<G_H<-.23 .
\end{gathered}
\]
For \(u\in[.019,.55]\) set \(a=u-d_*\) and
\begin{equation}\label{eq:path}
 \begin{aligned}
 x&=x_*+a/2,\quad y=y_*+a/2,\quad \lambda_*=h_*+vd_*,\\
 H_b&=H_*+a+\frac{1-v}{2\lambda_*}(u^2-d_*^2)
           +\frac{v(1-v)^2}{6}(u^2-d_*^2)^2 .
 \end{aligned}
\end{equation}
Then \(G(u,H_b,x,y;v)\ge .015 a^2\).
\end{lem}
The proof is a finite interval calculation given in
Appendix~\ref{app:boxes}. The proof of sharpness uses only this
branch. Other solutions of \eqref{eq:system} outside the boxes do
not affect the result.

\begin{center}
\begin{tabular}{@{}crr@{}}
\toprule
\(v=c^2\)&\(C(c)\)&\(q_*(v)\)\\
\midrule
\(0\)&1.000000000&0.120229139\\
\(1/16\)&1.001410875&0.120101815\\
\(1/4\)&1.005536962&0.119606254\\
\(1/2\)&1.010802374&0.118716402\\
\(3/4\)&1.015817243&0.117618416\\
\(1\)&1.020601494&0.116364734\\
\bottomrule
\end{tabular}
\end{center}
The last column is the limiting extremal value of \(t/c\) for
\(c>0\). Its entry at \(v=0\) is the continuation of that scale.

\section{The upper bound on every ray}\label{s:up}
For the proposed bound take
\[
 h=C/|1+z|,\qquad u=ht/c,\qquad
 m=hct=vu,\qquad n=ht^2=vu^2/h .
\]
The identity \(C^2=h^2+2vuh+vu^2\) gives
\begin{equation}\label{eq:h}
 h=\sqrt{C^2-v(1-v)u^2}-vu .
\end{equation}

\subsection{Small and large scales}
If \(u\le .019\), then \(W>.041>2u+u^2\), so \(h>1\).
The two resolvent factors are contractions.
If \(u\ge .55\), then \(D_*=t/(c\lambda)=u/C>.53\) because
\(C^2<1.046\). Write \(h_s=1/\lambda\).
Substituting \(v=(1-h_s^2)/(D_*(D_*+2h_s))\) gives
\[
 h_s^4\Delta=-\frac{(1-h_s)^2}{(D_*+2h_s)^2}\,
 \big[D_*^2(2h_s^2+4h_s+1)
       +2D_*h_s(h_s^2+2h_s-1)-4h_s^2\big].
\]
The bracket increases with \(D_*\ge .53\) for \(0\le h_s\le1\),
as its derivative is at least \(1.06(4h_s+1)-2h_s\).
At \(D_*=.53\) it equals \(P(h_s)/10^4\), with
\(P(x)=10600x^3-13182x^2+636x+2809\).
On \([0,3/4]\) and \([3/4,1]\), respectively, the coefficients
of \((1+y)^3P((a+by)/(1+y))\) for the endpoints \(a,b\)
of the interval are
\[
 (2809,8904,15729/8,343),\qquad (343,5733/8,1071,863)
\]
in increasing order. Thus \(\Delta<0\), and the scalar bound of
Theorem~\ref{t:count} suffices.

\subsection{A single positive-spectrum test}
For \(.019\le u\le .55\) take \(x,y,H_b\) from \eqref{eq:path}.
Taylor expansion of the square root in \eqref{eq:h} at
\(C^2-v(1-v)d_*^2=\lambda_*^2\) gives
\[
 h\ge h_b=1-vH_b .
\]
Indeed both square roots exceed \(0.96\) and the absolute quadratic
remainder is at most \(1/(8\cdot .96^3)<1/6\) times the squared
change in the radicand. We have \(h_b>.25\),
\(.10<x<.40,\ .23<y<.52\). With \(B_*=1-vu^2+y^2\), set
\begin{equation}\label{eq:choice}
 R=2ux/B_*,\quad r=vR,\quad L_1=vu(1-x),\quad
 \alpha_0=h_b(1-vx^2).
\end{equation}
Here \(B_*\ge1-.55^2\) and \(ry<1\).

In Lemma~\ref{l:squares} take \(e=r,\ A_0=1,\ B_0=b=0\) and
\(a=\alpha>0\). Let \(\ell=\sqrt{L_1/(\alpha r)}\).
Then \(r_0=\alpha r,\ w=r,\ L=L_1-m=-vux\), and
\begin{align}
 \zeta(\alpha)&=1-\alpha-2\sqrt{\alpha r L_1}+rvux,\notag\\
 Q(0)/n&=h(1-vx^2)-\alpha,\qquad
 Q(1)-Q(0)=r^2 y^2-\zeta(\alpha)^2 .
 \label{eq:sharpQ}
\end{align}
The role of \(G\) is the identity
\begin{equation}\label{eq:sg}
 \frac{v^2 G(u,H_b,x,y;v)}{B_*^2}
 =4\alpha_0 r L_1-\big(1-\alpha_0+r(vux-y)\big)^2 .
\end{equation}
By Lemma~\ref{l:data}, \(\zeta(\alpha_0)\le ry\).
The function \(\zeta\) decreases strictly from a value above
\(ry\). There is a unique \(0<\alpha\le\alpha_0\) with
\(\zeta(\alpha)=ry\). With this choice
\(Q(1)=Q(0)\ge0\), since \(h\ge h_b\). The lemma gives
\(n_{Y_z}(h)\le n_D(1)\), proving \eqref{eq:ray}.
When \(s_{k+1}(D)=1\), the same estimate controls every singular
value with index at least \(k+1\).

\section{A three-dimensional limiting family}\label{s:contact}
We show that the solution of \eqref{eq:system} produces a triple
of actual matrices. Fix \(v>0\), take \(u=d_*,\ h=h_*,\
H_0=H_*,\ x=x_*,\ y=y_*\) and set \(t=cq_*\). Thus
\(u=ht/c\). Use \eqref{eq:choice} and put
\begin{align}
 \alpha&=h(1-vx^2),\qquad
 w_*=\frac{H_0+hx^2+R(vux-y)}{2R},\qquad \ell=w_*/\alpha,\notag\\
 p&=\frac{1+r\ell}{2\ell},\qquad
 s=\frac{ux+u^2/(2\ell h)}{R},\qquad
 \sigma=\frac{1}{4sp},\quad M=p+\sigma .
 \label{eq:ps}
\end{align}
The enclosures in Appendix~\ref{app:boxes} give
\[
\begin{gathered}
 .031<R<.039,\quad 1.58<w_*<1.61,\quad1.60<\ell<1.79,\\
 .295<p<.312,\qquad .645<s<.659 .
\end{gathered}
\]
Since \(G=0\) and \(w_*>0\), \eqref{eq:sg} gives
\(w_*^2=\alpha L_1/r\). In particular \(L_1=\alpha r\ell^2\),
\(\zeta=ry\), and \(Q(0)=Q(1)=0\).

\subsection{The zero of the limiting characteristic polynomial}
At fixed \(u,H_0,v\), the derivatives in \(x,y\) of
\[
 1-\alpha+r(vux-y)-2\sqrt{\alpha r L_1}
\]
vanish by \eqref{eq:system} and \eqref{eq:sg}, since the other
factor in the difference of squares is nonzero. In differentiating
we use \(\alpha=h(1-vx^2)\), \(r=2vux/B_*\) and \(L_1=vu(1-x)\).
The derivatives in \(y\) and \(x\), in that order, give
\begin{equation}\label{eq:stationary}
 w_*=vux-y+B_*/(2y),\qquad
 (1+r\ell)(2hx+u/\ell)=u/y .
\end{equation}
Indeed \(r_y=-2yr/B_*\), \(r_x=r/x\), and the coefficient of
the differential of \(r\) is \(vux-y-w_*\).
In particular \(2hRys(1+r\ell)=u^2\).

We record an elementary elimination to identify the correct
root. For a variable \(a>0\) write \(Z=p-a/2,\ Z'=Z/(2p)\) and
\begin{align*}
 \mathcal B(a)={}&h(1+a^2s)+2mZ^2/p+n(Z^2+(Z')^2/s)
                    -2Z'-2asZ-a^2s(1-s)/n .
\end{align*}
Here \(Z'\) is a second scalar. Replace \(r\) in the
one-test identity by \(a\), keeping \(\alpha,L_1\) fixed, and put
\[
\begin{gathered}
 \ell_a=\sqrt{L_1/(\alpha a)},\quad L=L_1-m,\quad
 \zeta_a=1-\alpha-2\alpha a\ell_a-aL,\\
 Q_a(b)=n(h(1+a^2 b)-\alpha)-(L+ab)^2-\zeta_a^2 b .
\end{gathered}
\]
Expanding the squares gives
\begin{align}
 \mathcal B(a)={}&
 \frac{2\alpha a}{p}(1/2-\ell_a Z)^2
 +\frac{(1-s)Q_a(0)+sQ_a(1)}n\notag\\
 &+n\left[\left(Z-\frac{L+as}{n}\right)^2+
          \frac1s\left(Z'-\frac{\zeta_a s}{n}\right)^2\right] .
 \label{eq:discr}
\end{align}
At \(a=r\), \eqref{eq:ps} and \eqref{eq:stationary} give
\(Z=1/(2\ell)=(L+rs)/n\) and
\(Z'=1/(2(1+r\ell))=\zeta s/n\). All three squares vanish.
Also \(Q_a(0)\) vanishes identically and
\[
 \left.\tfrac12\partial_a Q_a(1)\right|_{a=r}
 =vux-r(1-vu^2)+ry(w_*-vux)=0
\]
by the first equation in \eqref{eq:stationary}.
Thus \(\mathcal B(r)=\mathcal B'(r)=0\).

Writing \(\mathcal B(a)=b_0+b_1a+b_2a^2\), we have
\begin{align*}
 b_0&=h+2mp+npM-1,\qquad
 b_1p=1/2-2mp-npM-2p^2s,\\
 b_2&=s(h+1)+m/(2p)+nM/(4p)-s(1-s)/n .
\end{align*}
With \(\cR(x)=|1+zx|^2\), substitution yields
\begin{align}
 0=4b_2b_0-b_1^2&=\frac{4s(s-1)}{n}\mathcal F,\notag\\
 \mathcal F&=h-1+2mp+n\left(pM+
              \frac{sM^2-h^2\cR(M)}{1-s}\right).
 \label{eq:F}
\end{align}
The computation uses \(h^2\cR(M)=h^2+2hmM+hnM^2\).

\subsection{Identification of the third singular value}
For \(T>M\) take
\begin{equation}\label{eq:matrices}
 A=B=N_T=\begin{pmatrix}
 p&1/(2\sqrt s)&0\\1/(2\sqrt s)&\sigma&0\\0&0&T
 \end{pmatrix},\qquad
 X=\begin{pmatrix}
 0&-\sqrt s&0\\\sqrt s&0&-\sqrt{1-s}\\0&\sqrt{1-s}&0
 \end{pmatrix}.
\end{equation}
The eigenvalues of \(N_T\) are \(0,M,T\), and \(X\) has
singular values \(1,1,0\). In the eigenbasis with first two
vectors \((-\sqrt\sigma,\sqrt p,0)\tr/\sqrt M\) and
\((\sqrt p,\sqrt\sigma,0)\tr/\sqrt M\), remove the resolvent
phases by unitary factors. The resulting real symmetric matrix
has zero diagonal. Its three off-diagonal entries have negative
product, with squares
\[
 U=\frac{sM^2}{\cR(M)},\quad V_T=\frac{(1-s)pT^2}{M\cR(T)},\quad
 Z_T=\frac{(1-s)\sigma(T-M)^2}{M\cR(T)\cR(M)}.
\]
Let \(S_T=U+V_T+Z_T\). The matrix has two positive eigenvalues
and one negative eigenvalue of magnitude equal to their sum.
The smaller positive eigenvalue is the third singular value. It
is the unique root in \(0<y\le\sqrt{S_T/3}\) of
\begin{equation}\label{eq:root}
 y(S_T-y^2)=2\sqrt{UV_T Z_T}.
\end{equation}
For the input put \(\cR=1\). Then
\(S_T\sim(1-s)T^2\) and \(2\sqrt{UV_T Z_T}/S_T\to1\).
The small root stays bounded since \(1-y^2/S_T\ge2/3\).
Hence \(s_3(D)\to1\), while both other singular values diverge.

For the output \(V_T\to(1-s)p/(Mt^2)\) and
\(Z_T\to(1-s)\sigma/(Mt^2\cR(M))\).
Now \eqref{eq:F} says precisely
\[
 0=\mathcal F=\frac{h(S_\infty-h^2)t^2\cR(M)}{1-s}-1 .
\]
This is the limiting cubic at \(h\). Moreover \(M<1.63\),
\(t<.121\), and \(\cR(M)<1.44\), whence
\(S_\infty\ge(1-s)/(t^2\cR(M))>16>3h^2\).
Thus the selected root gives \(\lim s_3(Y_z)=h\).
Dividing the two positive matrices by the exact input third
singular value preserves this limit, by the same formula with
the rescaled parameter.

For integers \(k\ge2m,\ m\ge1\), take \(m\) copies and add
\(k-2m\) scalar blocks with input greater than one and output
greater than \(h\). Such blocks exist because \(1/t>h\).
This proves sharpness for the indices in Theorem~\ref{t:ray}.
On the imaginary axis scalar blocks give equality directly.

\section{The scale and the size of near extremizers}\label{s:size}
The gap in the polynomial estimate controls the scale. The
noncommuting squares in \eqref{eq:squares} also impose a cost on
bounded spectral ranges.

\begin{prop}\label{p:rigid}
Suppose \(c>0,\ d_j>0\). Set \(Q=|z|d_j/c\),
\(L_0=\max(\|A\|,\|B\|)/d_j\), and
\(\mathcal D=C(c)-|1+zd_j|s_j(Y_z)/d_j\).
There is an absolute constant \(a_0>0\) such that
\begin{equation}\label{eq:loss}
 \mathcal D\ge a_0 v\left[L_0^{-1}+
                \min\{1,(Q-q_*(v))^2\}\right].
\end{equation}
For each \(j\ge3\), the family \eqref{eq:matrices} with scalar
blocks gives the reverse estimate with another absolute constant
for \(Q\) near \(q_*(v)\) and \(T\) sufficiently large.
\end{prop}
\begin{proof}
Normalize \(d_j=1\). Then \(L_0=\|N\|\ge1\), since subtracting
\(L_0 I/2\) from \(N\) gives \(\|H\|\le L_0\).
At both exterior scales in Section~\ref{s:up},
\(\mathcal D\ge a_1v\) for an absolute \(a_1>0\).
At the small end this follows by subtracting \(1+2vu+vu^2\)
from \(C^2\) and using \(s_j(Y_z)\le1\).
At the large end use \(C-1=vW/(C+1)\).

In the middle range \(h,n/v,r/v,L_1/v\) are bounded above and
bounded away from zero. The equation \(\zeta=ry\) gives
\[
 \sqrt\alpha=\sqrt{1+r(vu-y)}-\sqrt{rL_1}.
\]
The difference of the radicands is \(1+r(vux-y)\), uniformly
positive. Thus \(\alpha,\ell\) and their reciprocals are bounded,
and \(\|U_0/n\|\) is bounded since \(\zeta=ry\).
The right side of \eqref{eq:sg} factors as
\[
 (ry-\zeta(\alpha_0))
 \big(2\sqrt{\alpha_0 r L_1}+1-\alpha_0+r(vux-y)\big).
\]
The second factor is \(O(v)\), and \(|\zeta'|\) is bounded on
\([\alpha,\alpha_0]\). Lemma~\ref{l:data} gives
\(Q(0)/n=Q(1)/n\ge\alpha_0-\alpha\ge a_2 v(u-d_*)^2\),
where \(Q(s)\) here denotes the polynomial \eqref{eq:Q}.

Let \(y_0=s_j(Y_z)\). We need only consider small \(\mathcal D\).
For \(0<\eta<y_0\), pull back the subspace of \(R_z H R_z\)
strictly above \(y_0-\eta\) by the map \(P^{-1}R_z\).
Its image has dimension at least \(j\), so it contains a unit
vector \(E\) in the spectral subspace of \(H\) at most one.
Put \(e=PE,\ V=KE,\ M=Ne,\ Z=\|(I+zN)e\|\).
Denote the right side of \eqref{eq:squares} by \(\mathcal E\).
Then
\begin{equation}\label{eq:pull}
 0\le\alpha\inn{(I-H)E}{E}+\inn{\mathcal E E}{E}
 \le (h-y_0+\eta)Z^2 .
\end{equation}
The second square bounds \(Z\) by
\[
 Z\le\|P\|+t\|U_0/n\|+\sqrt{(h-y_0+\eta)/h}\,Z ,
\]
so \(Z\) stays bounded for small \(\mathcal D,\eta\).
Letting \(\eta\downarrow0\) yields
\(\mathcal D\ge a_3v(u-d_*)^2\).
Now \(u=CQ/\sqrt{1+v(2Q+Q^2)}\ge Q/(1+Q)\).
Hence \(Q\) is bounded here and the derivative of \(u\) in
\(Q\), equal to \(C(1+vQ)/(1+v(2Q+Q^2))^{3/2}\), is bounded
below by a positive constant. This gives the scale term.

If the other term failed, there would be a sequence with
\(L_0\mathcal D/v\to0\). Choose \(\eta\) so that
\(L_0\eta/v\to0\) as well. Then \(u-d_*\to0\).
Pass to a subsequence on which \(v\) has a limit in \([0,1]\).
All scalar parameters have their contact limits from
\eqref{eq:ps}, including \(r/v,\ L_1/v,\ n/v\) and \(\ell\),
which extend continuously to \(v=0\).
Put \(J=I+K^2\). From \eqref{eq:pull} we get in norm
\begin{equation}\label{eq:almost}
 (H-I)E=o(1),\quad N(V-\ell e)=o(1),\quad
 M=U_0E/n+o(1),\quad KJE=o(1).
\end{equation}
For the first two statements use the bounds \(1+L_0,L_0\)
on the relevant positive operators, with \(I-H\) restricted to
its nonnegative spectral subspace. For the last statement,
\(0\le J\le I\) and the remainder
\(r^2(-K^2)J/n\) in \eqref{eq:Q} controls
\((r^2/n)\|KJE\|^2\), with \(r^2/n\asymp v\).

Since \(NE=M+rNV\), the first two relations yield
\(E=(\ell I-(1+r\ell)K)M+o(1)\).
Multiply by \(J\) and use \(U_0= -vux I+ryK-rK^2\)
in \eqref{eq:almost}. This gives
\(JE=-\ell vux\,JE/n+o(1)\), and hence \(JE=o(1)\).
Consequently \(\|V\|^2\to1\) and
\[
 1+o(1)=2\inn{NV}{E}
       =2\ell(r-vux)/n+o(1).
\]
With \(n=vu^2/h\) and \(r=vR\), this would force \(s\to1\)
in \eqref{eq:ps}, contradicting \(s<.659\).
This proves \eqref{eq:loss} and the strictness in
Theorem~\ref{t:ray}.

For the reverse bound put \(\nu=1/T\), let \(t=cQ\), and write
\[
 A_1=1+v(2QM+Q^2 M^2),\qquad B_1=\nu^2+v(2Q\nu+Q^2).
\]
After clearing denominators, \eqref{eq:root} becomes
\[
 y\left[(sM^2-y^2A_1)B_1+
   (1-s)\frac{p A_1+\sigma(1-\nu M)^2}{M}\right]
   -(1-s)(1-\nu M)=0,
\]
where \(M=p+\sigma\) again. At \(Q=q_*(v),\nu=0\) the derivative
in \(y\) at \(h_*\) is \((S_\infty-3h_*^2)A_1B_1\) for \(v>0\),
bounded below uniformly since \(S_\infty>16\) and
\(S_\infty A_1B_1\ge1-s\). At \(v=0\) it is \(1-s\).
The implicit function theorem and compactness give a uniformly
analytic small root \(y(v,Q,\nu)\) near the contact curve.
For the input put \(A_1=1,\ B_1=\nu^2\), retaining the \(v\)
dependence of \(p,s\). Its small root \(\mu(v,\nu)\) is analytic,
with \(\mu(v,0)=1\).
The normalized ratio equals
\[
 \mathcal A(v,Q,\nu)=
 \frac{\sqrt{1+v(2Q+Q^2)}}{\mu(v,\nu)}
 y\big(v,Q/\mu(v,\nu),\nu\big).
\]
We have \(\mathcal A(0,Q,\nu)=1\), so bounded mixed derivatives
give \(\partial_\nu\mathcal A=O(v)\) and
\(\partial_Q^2\mathcal A=O(v)\). For small \(v\) work in a common
neighborhood of \(q_*(0)\), and elsewhere use compactness away
from zero. Since \(\mathcal A(v,Q,0)\) is maximal at \(Q=q_*(v)\),
Taylor's theorem gives
\(C-\mathcal A=O(v(\nu+(Q-q_*)^2))\).
Now \(L_0=T/\mu(v,\nu)\asymp1/\nu\). Additional scalar blocks
of input two have output greater than one in a sufficiently
small uniform neighborhood, giving the same comparison for all
\(j\ge3\).
\end{proof}

\appendix
\section{A reproducible interval proof}\label{app:boxes}
This appendix gives the finite calculation for Lemma~\ref{l:data}.
The accompanying \texttt{ray\_certificate.py} implements the
following prescription with the Python standard library. All
terminating decimals in an inequality are rational numbers.

\subsection{Root boxes}
Let \(f\) consist of the four left sides of \eqref{eq:system} in
the order printed, with \(z_0=(u,H_0,x,y)\) as the unknown and
\(v\) as parameter. Write \(J=f_{z_0}\).
Divide \([0,1]\) into 512 closed intervals of equal length.
For each interval \(I\), denote its midpoint by \(v_0\).
Starting at
\[
 (120-14v_0,\ 105-19v_0,\ 173-14v_0,\ 286+2v_0)/1000 ,
\]
take four Newton steps at \(v_0\), rounding each new coordinate
to the nearest multiple of \(10^{-20}\), with ties to even.
Let \(z_c\) be the result and \(A\) the inverse of \(J(z_c,v_0)\)
rounded entrywise the same way. These operations use exact
rational arithmetic before each rounding.

Use the cube \(B_0\) centered at \(z_c\) of radius
\(\rho=1/12000\) for the supremum norm. Enclose
\begin{align*}
 Q&=\sup_{z_0\in B_0,\ v\in I}\|I_4-AJ(z_0,v)\|_\infty,\\
 E&=\sup_{v\in I}\|A f(z_c,v)\|_\infty
\end{align*}
by interval evaluation. In the first line use the maximum
absolute row sum. In the second line use
\(A f(z_c,v_0)+(I-v_0)A f_v(z_c,I)\). Denote the two upper
bounds by \(\ol Q,\ol E\). The bounds obtained are
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Test & Certified result\\
\midrule
Largest \(\ol Q\) & \(<0.096\)\\
Largest outward radius \(\ol E/(1-\ol Q)\) & \(<0.000023\)\\
Strict inclusions at common endpoints & \(511/511\)\\
Smallest lower Bernstein coefficient & \(>0.01583\)\\
\bottomrule
\end{tabular}
\end{center}
Thus \(z_0\mapsto z_0-Af(z_0,v)\) is a contraction mapping the
cube into itself. In particular \(AJ\) is invertible throughout
the cube, hence \(A\) and \(J\) are invertible. The unique root
in the cube lies in the concentric cube \(B_1\) of the outward
radius above. The previous \(B_1\) lies strictly in the next
\(B_0\) at every join. This glues the analytic branches by
uniqueness and the implicit function theorem.

\subsection{Interval operations and polynomial signs}
An enclosure has endpoints \(a/S,b/S\) with integer \(a,b\)
and \(S=10^{24}\). For addition and negation use exact endpoint
arithmetic. For multiplication take the minimum and maximum of
the four integer products, divide by \(S\), and take the floor
and ceiling respectively. For the reciprocal, with \(ab>0\),
the new endpoints in integer units are
\(\lfloor S^2/b\rfloor,\lceil S^2/a\rceil\).
The code differentiates \eqref{eq:G} by the sum and product
rules before interval evaluation.

On \(B_1\times I\), evaluate \eqref{eq:W}, \eqref{eq:choice}
at contact, and \eqref{eq:ps}. Evaluate the derivative by
\[
 W'=H_*^2-2d_*H_*+2(h_*+vd_*)\,G_v/G_H .
\]
This follows from \eqref{eq:system} by differentiation of \(G=0\).
All ranges used in Lemma~\ref{l:data} and Section~\ref{s:contact}
are checked by strict enclosure, with \(h_*\le1\) immediate.
Also \(W+vW'>0\), proving monotonicity of \(C\).

To verify \eqref{eq:path}, expand \(G\) in powers of \(a=u-d_*\)
by polynomial multiplication. Its constant coefficient vanishes
by \(G=0\). Its linear coefficient vanishes by \eqref{eq:system}
since \(H_b'(d_*)=(h_*+d_*)/(h_*+vd_*)\).
These are identities at the true root. Discarding these two
terms leaves \(a^2\sum_{i=0}^{14}c_i a^i\).
For \(b=.019-d_*\) and \(b=.55-d_*\), substitute \(a=bw\),
\(0\le w\le1\). The 15 Bernstein coefficients of the quotient are
\[
 \sum_{i=0}^j \frac{\binom ji}{\binom{14}i} c_i b^i,
 \qquad j=0,\ldots,14.
\]
Interval evaluation gives the lower bound in the table for all
\(512\cdot2\cdot15=15360\) coefficients. Since the Bernstein
basis is nonnegative and sums to one, Lemma~\ref{l:data} follows.
For each tabulated angle the same contraction with a point
parameter gives a refined enclosure inside the original cube.

\section{An algebraic check on the real axis}\label{app:real}
For a list \(a=(a_0,\ldots,a_j)\) write
\([a](x)=\sum_{i=0}^j a_i x^i\).
The real constant \(C(1)\) is the unique root in
\((1.02060,1.02061)\) of
\begin{align*}
 P(X)={}&320 X^{14}+1184 X^{13}+6592 X^{12}+15056 X^{11}
     +203241 X^{10}\\
 &-589312 X^9-4713 X^8+2846834 X^7-4840779 X^6+1404564 X^5\\
 &+3809166 X^4-4161520 X^3+988524 X^2+306734 X+15413 .
\end{align*}
Here is an exact verification without elimination software.
Let \(b\) be the unique root in \((.18144,.18145)\) of
\([B](b)=0\) and define the lists
\begin{align*}
 B&=(2,-2,-51,-28,172,140,-105,-168,-6,70,27,-12,-8,0,1),\\
 V_C&=(16,322,558,-1565,-1894,933,1984,218,\\
    &\hspace{23mm} -824,-332,130,99,-2,-11),\\
 V_D&=(-158,764,2881,-4305,-7153,1511,6968,1596,\\
    &\hspace{23mm} -2598,-1444,375,373,21,-47),\\
 V_X&=(258,-1098,-2477,3394,5013,-1154,-4650,-922,\\
    &\hspace{23mm}1668,888,-249,-224,-11,28).
\end{align*}
Put \(C_0=[V_C](b)/80,\ d=[V_D](b)/400,\ x=[V_X](b)/16\).
The remainders on division by \([B]\) of \(P(C_0)\) and all four
left sides of \eqref{eq:system} at
\((d,1-C_0+d,x,b+d;1)\) vanish.
For both isolating intervals the endpoint values have opposite
signs. If the derivative at the left endpoint plus \(t\) is
\(\sum_i a_i t^i\), then
\(|a_0|>\sum_{i\ge1}|a_i|\cdot10^{-5i}\) for both polynomials.
Bisection 65 times places the displayed quadruple strictly inside
the last cube of Appendix~\ref{app:boxes}, and \(C_0\) inside
the isolating interval for \(P\). Thus \(C_0=h_*+d_*=C(1)\).
The file \texttt{real\_axis.py} performs these rational checks.

\subsection*{Verification files}
The file \texttt{anc/README.txt} gives instructions for all twelve
programs. The exact checks for the opening table appear in
\texttt{anc/opening.txt}. The interval certificates support the
sharp constant on each ray. The counting theorem has a separate
algebraic proof.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research project and selected this result for the Complex Geometry of Integers series. He requested the three-scale comparison in the opening example, the discussion of the related work coordinated by Floris Alderliefste and the inclusion of the verification programs and logs.

OpenAI's ChatGPT and Codex assisted with mathematical development, proof review, comparison with prior work, verification code and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\emph{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}